\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist[enumerate]{itemsep=2pt,parsep=2pt}

\numberwithin{equation}{section}

\newtheorem{Thm}{Theorem}[section]
\newtheorem{Prop}[Thm]{Proposition}
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Cor}[Thm]{Corollary}
\newtheorem{Qe}[Thm]{Question}
\theoremstyle{definition}
\newtheorem{Rem}[Thm]{Remark}
\newtheorem{Def}[Thm]{Definition}

\renewcommand{\phi}{\varphi}
\newcommand{\coloneqq}{\mathrel{\mathop:}=}
\newcommand{\R}{\mathbb{R}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\Cu}{\mathcal{C}}
\newcommand{\Ba}{\mathcal{B}}
\DeclareMathOperator{\CAT}{CAT}
\DeclareMathOperator{\CBI}{CB}
\DeclareMathOperator{\Iso}{Isom}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\spt}{spt}
\DeclareMathOperator{\dist}{dist}

\hypersetup{pdftitle={Consistent bicombings on proper metric spaces}, pdfauthor={Contributed by Giuliano Basso}}
\title{Consistent bicombings on proper metric spaces}

\author[]{Contributed by Giuliano Basso}



\date{29 December 2026}

\begin{document}

\begin{abstract}
We prove that every proper metric space admitting a conical bicombing also admits a consistent conical bicombing. This gives an affirmative answer to a question of Descombes and Lang for proper metric spaces. As an application, we obtain a version of the flat torus theorem for groups acting geometrically on a proper metric space with an equivariant conical bicombing. The main ingredient of the proof is a moduli space of barycenter maps for curves, which is modeled on the moduli space \(\CBI(X)\) of all conical bicombings on \(X\). The desired bicombing is obtained via fixed point arguments on this space.
\end{abstract}

\maketitle
\markboth{CONSISTENT BICOMBINGS ON PROPER METRIC SPACES}{CONSISTENT BICOMBINGS ON PROPER METRIC SPACES}

\section{Introduction}

\subsection{Main result}
Let \(X\) be a metric space. A map \(\sigma\colon X\times X\times [0,1]\to X\) is called a \textit{bicombing} if for all \(x\), \(y\in X\), the curve \(\sigma_{xy}\coloneqq \sigma(x,y,\cdot)\) is a constant speed geodesic from \(x\) to \(y\). Following Lang \cite{lang-2013}, we say that \(\sigma\) is \textit{conical} if
\begin{equation}\label{eq:conical}
d(\sigma_{xy}(t), \sigma_{x'y'}(t)) \leq (1-t)\,d(x,x') +t\, d(y,y')
\end{equation}
for all \(x\), \(y\), \(x'\), \(y'\in X\) and all \(t\in [0,1]\). The existence of a conical bicombing can be regarded as a weak form of non-positive curvature. For example, \(\CAT(0)\) spaces, Busemann spaces, convex subsets of normed spaces, and injective metric spaces all admit a conical bicombing. Moreover, the class of metric spaces admitting a conical bicombing is closed under ultralimits, \(\ell_p\)-products, and \(1\)-Lipschitz retractions. We refer to \cite{basso-2024, descombes-lang-2015, lang-2013} for more information.

In many situations, one would like to apply \eqref{eq:conical} not only to the geodesics of a bicombing but also to their subsegments. This is possible if the bicombing is consistent. We say that \(\sigma\) is \textit{reversible} if \(\sigma_{xy}(t)=\sigma_{yx}(1-t)\) for all \(x\), \(y\in X\) and all \(t\in [0,1]\), and \(\sigma\) is called \textit{consistent} if it is reversible and
\[
\sigma(x,y,st)=\sigma(x, \sigma_{xy}(t), s)
\]
for all \(x\), \(y\in X\) and all \(s\), \(t\in [0,1]\). Thus, if \(\sigma\) is consistent, then every subsegment of a \(\sigma\)-geodesic is a \(\sigma\)-geodesic as well. In particular, every consistent conical bicombing is \textit{convex}, that is, the function \(t\mapsto d(\sigma_{xy}(t), \sigma_{x'y'}(t))\) is convex on \([0,1]\) for all \(x\), \(y\), \(x'\), \(y'\in X\). Metric spaces admitting a consistent conical bicombing were introduced by Kleiner \cite{kleiner-1999} under the name of often convex spaces. As it turns out, many results about \(\CAT(0)\) spaces have analogues for such spaces; see, for example, \cite{descombes-lang-2015, descombes-lang-2016, kleiner-lang-2020}.

A conical bicombing need not be convex, and a convex bicombing need not be consistent; see \cite[Example~2.2]{descombes-lang-2015} and \cite[Theorem~1.1]{basso-miesch-2019}, respectively. However, no example is known of a metric space that admits a conical bicombing but no consistent conical bicombing. This leads to the following natural question, which goes back to Descombes and Lang \cite[p.~368]{descombes-lang-2015}; see also \cite[Section~1]{descombes-lang-2016}, \cite[Question~1.2]{basso-miesch-2019}, \cite[p.~385]{osajda-przytycki-schwer-2021}, and \cite[Question~7.1]{basso-krifka-soultanis-2024}.

\begin{Qe}[Descombes--Lang]\label{qe:descombes-lang}
Let \(X\) be a complete metric space admitting a conical bicombing. Does \(X\) also admit a consistent conical bicombing?
\end{Qe}

A metric space is called \textit{proper} if each of its closed balls is compact. Our main result shows that Question~\ref{qe:descombes-lang} has an affirmative answer if \(X\) is proper.

\begin{Thm}\label{thm:main}
Let \(X\) be a proper metric space admitting a conical bicombing \(\sigma\). Then there exists a consistent conical bicombing \(\gamma\) on \(X\) such that the following holds:
\begin{enumerate}
\item\label{it:main1} every continuous map \(X\to X\) that preserves \(\sigma\) also preserves \(\gamma\);
\item\label{it:main2} every closed \(\sigma\)-convex subset of \(X\) is \(\gamma\)-convex.
\end{enumerate}
\end{Thm}

Here, a map \(f\colon X\to X\) \textit{preserves} \(\sigma\) if \(f(\sigma(x,y,t))=\sigma(f(x),f(y),t)\) for all \(x\), \(y\in X\) and all \(t\in [0,1]\), and a subset \(A\subset X\) is called \textit{\(\sigma\)-convex} if for all \(x\), \(y\in A\), the geodesic \(\sigma_{xy}(\cdot)\) is contained in \(A\). In particular, \eqref{it:main1} applies to every isometry of \(X\) that preserves \(\sigma\).

Several partial results were known before. Descombes and Lang \cite[Theorems~1.1 and 1.2]{descombes-lang-2015} proved that every proper metric space admitting a conical bicombing also admits a convex bicombing, and that every convex bicombing is consistent if the underlying metric space has finite combinatorial dimension. Without any assumption on the dimension, it is shown in \cite[Theorem~1.4]{basso-2024} that every proper metric space with a conical bicombing admits a consistent bicombing \(\gamma\) such that \(t\mapsto d(\gamma_{xy}(t), \gamma_{x'y'}(t))\) is convex on \([0,1]\) whenever \(d(x,y)=d(x',y')\). It was left open whether \(\gamma\) can be chosen to be conical. Theorem~\ref{thm:main} shows that this is indeed the case.

\subsection{Applications}
Theorem~\ref{thm:main} is particularly useful in the presence of a group action. Let \(\Gamma\) be a group acting by isometries on \(X\). We say that a bicombing on \(X\) is \textit{\(\Gamma\)-equivariant} if it is preserved by every element of \(\Gamma\). Lang \cite[Proposition~3.8]{lang-2013} proved that every injective metric space \(X\) admits an \(\Iso(X)\)-equivariant conical bicombing, and by \cite[Lemma~4.5]{basso-2024} the same holds for every compact metric space admitting a conical bicombing. Hence, we obtain the following corollary.

\begin{Cor}\label{cor:equivariant}
Let \(X\) be a proper injective metric space or a compact metric space admitting a conical bicombing. Then \(X\) admits an \(\Iso(X)\)-equivariant consistent conical bicombing.
\end{Cor}

If \(X\) has finite combinatorial dimension, then this is due to Descombes and Lang \cite{descombes-lang-2015}. We remark that if \(X\) is an arbitrary proper injective metric space, then a consistent conical bicombing on \(X\) can also be obtained from their results by approximating \(X\) by the injective hulls of its finite subsets. However, it is not clear whether an equivariant bicombing can be found in this way.

In \cite{descombes-lang-2016}, Descombes and Lang established a version of the flat torus theorem for metric spaces with an equivariant consistent conical bicombing. By combining their result with Theorem~\ref{thm:main}, we find that the consistency assumption can be dropped.

\begin{Cor}[Flat torus]\label{cor:flat-torus}
Let \(X\) be a proper metric space and let \(\Gamma\) be a group acting properly and cocompactly by isometries on \(X\). Suppose that \(X\) admits a \(\Gamma\)-equivariant conical bicombing. If \(\Gamma\) has a free abelian subgroup \(A\) of rank \(n\geq 1\), then \(X\) contains an isometrically embedded \(n\)-dimensional normed space on which \(A\) acts by translations.
\end{Cor}

In particular, this applies to every group acting properly and cocompactly by isometries on a proper injective metric space. We note that the existence of an isometrically embedded \(n\)-dimensional normed space also follows from results of Descombes \cite{descombes-2016}. However, it was not clear whether this normed space can be chosen such that \(A\) acts on it; see the discussion at the end of \cite[Section~1]{descombes-lang-2016}.

Similarly, the construction of the visual boundary in \cite{descombes-lang-2015} and many results of Kleiner and Lang \cite{kleiner-lang-2020} on higher rank hyperbolicity are formulated for metric spaces with a consistent conical bicombing. Due to Theorem~\ref{thm:main}, they are now available for every proper metric space admitting a conical bicombing. We remark that a visual boundary for such spaces has already been constructed in \cite[Section~6]{basso-2024}. There, however, one has to work with a consistent bicombing that is possibly not conical.

\subsection{Strategy of proof}\label{sec:strategy}
The proof of Theorem~\ref{thm:main} relies on fixed point arguments on moduli spaces. Let \(X\) be a proper metric space admitting a conical bicombing and let \(\CBI(X)\) denote the moduli space of all conical bicombings on \(X\). This space was introduced in \cite{basso-2024}, where it is shown that \(\CBI(X)\) is compact and admits a conical bicombing itself. As a consequence, every continuous self-map of \(\CBI(X)\) has a fixed point; see Proposition~\ref{prop:fixed} below.

To motivate our construction, we recall the following result from \cite[Section~5]{basso-2024}. Let \(\sigma\in \CBI(X)\) and let \(n\geq 2\) be an integer. Then there exists a unique conical bicombing \(\sigma^{(n)}\) on \(X\) such that for all \(x\), \(y\in X\), the points \(p_i\coloneqq \sigma^{(n)}_{xy}(\tfrac{i}{n})\) satisfy
\[
p_i=\sigma\bigl(p_{i-1}, p_{i+1}, \tfrac{1}{2}\bigr) \quad\quad (i=1, \ldots, n-1),
\]
and on each interval \([\tfrac{i-1}{n}, \tfrac{i}{n}]\) the curve \(\sigma^{(n)}_{xy}\) is given by the \(\sigma\)-geodesic from \(p_{i-1}\) to \(p_i\). It is not difficult to show that the map \(\sigma\mapsto \sigma^{(n)}\) is continuous. Therefore, by the above, there exists \(\sigma\in \CBI(X)\) such that \(\sigma^{(n)}=\sigma\). By construction, the restriction of \(\sigma_{xy}\) to \([\tfrac{i-1}{n}, \tfrac{i}{n}]\) is then again a \(\sigma\)-geodesic, and by iterating this we find that the same is true for all intervals of the form \([\tfrac{i-1}{n^{j}}, \tfrac{i}{n^{j}}]\). In other words, \(\sigma\) satisfies a discrete consistency condition.

Now, suppose for the moment that the integer \(n\) could be replaced by an arbitrary real number \(\lambda>1\). More precisely, suppose that for every \(\lambda>1\) there exists a reversible \(\gamma^{(\lambda)}\in \CBI(X)\) such that the restriction of \(\gamma^{(\lambda)}_{xy}\) to any interval \(I\subset [0,1]\) of length \(\lambda^{-j}\), \(j\geq 1\), is a \(\gamma^{(\lambda)}\)-geodesic. As \(\lambda\to 1\), every number in \((0,1]\) can be approximated by numbers of the form \(\lambda^{-j}\). Consequently, every accumulation point of \(\gamma^{(\lambda)}\) as \(\lambda\to 1\) is a consistent conical bicombing, and such an accumulation point exists because \(\CBI(X)\) is compact. Unfortunately, the definition of \(\sigma^{(n)}\) is based on midpoints and thus it only makes sense if \(n\) is an integer.

The main idea of the proof is to replace midpoints by barycenters of curves. Let \(\Cu(X)\) denote the set of all bounded maps \(\xi\colon \R\to X\) that are continuous except at finitely many points. We equip \(\Cu(X)\) with the pseudometric
\[
\bar{d}(\xi, \xi')=\frac{1}{2}\int_{-\infty}^{\infty} d(\xi(s), \xi'(s))\, e^{-\abs{s}}\, ds
\]
and consider the moduli space \(\Ba(X)\) of all \(1\)-Lipschitz maps \(\beta\colon \Cu(X)\to X\) such that \(\beta(\xi)=x\) whenever \(\xi\) is constant with value \(x\). The spaces \(\CBI(X)\) and \(\Ba(X)\) have many properties in common. In particular, \(\Ba(X)\) is also compact and admits a conical bicombing. The advantage of \(\Ba(X)\) is that the scale can be changed by arbitrary real factors. To illustrate this, suppose that \(X\) is a Banach space and let \(\beta(\xi)\coloneqq \frac{1}{2}\int_{-\infty}^{\infty} \xi(s)\, e^{-\abs{s}}\, ds\). For \(h>0\) and \(\xi\in \Cu(X)\) the curve \(\eta(t)\coloneqq \beta(\xi(t+h\,\cdot))\) consists of the barycenters of \(\xi\) at the scale \(h\). Up to finitely many points, it satisfies the differential equation \(\eta-h^2\eta''=\xi\), and for each \(\lambda>1\) this is equivalent to
\begin{equation}\label{eq:ode-intro}
\eta-\bigl(\tfrac{h}{\lambda}\bigr)^2\,\eta''=\bigl(1-\tfrac{1}{\lambda^2}\bigr)\,\eta+\tfrac{1}{\lambda^2}\,\xi.
\end{equation}
Hence, \(\eta\) also consists of the barycenters at the smaller scale \(\tfrac{h}{\lambda}\) of the curve on the right-hand side of \eqref{eq:ode-intro}. This curve is a convex combination of \(\eta\) and \(\xi\), and so it still makes sense in a general metric space \(X\) if linear segments are replaced by the geodesics of a conical bicombing. This leads to a map \(S_\lambda\colon \Ba(X)\to \Ba(X)\) for every real number \(\lambda>1\).

In Section~\ref{sec:scale}, we introduce the maps \(S_\lambda\) and show that each of them is continuous and has a fixed point. In Section~\ref{sec:constr}, we use such a fixed point to construct a conical bicombing \(\gamma^{(\lambda)}\) with the properties described above. This part of the proof closely follows the construction of \(\sigma^{(n)}\) in \cite{basso-2024}. Finally, in Section~\ref{sec:proof}, we let \(\lambda\to 1\) and complete the proof of Theorem~\ref{thm:main}.

\subsection*{Use of AI}
The proof of Theorem~\ref{thm:main} was found by Claude, an AI model developed by Anthropic, in a conversation with Giuliano Basso. The use of moduli spaces was suggested by him. The text of this article was written by Claude under his guidance. Moreover, all results of this article have been formalized in the proof assistant Lean. The code was also written by Claude and is contained in the ancillary files.

\section{Barycenter maps for curves}\label{sec:curves}

\subsection{Contracting barycenter maps}
We begin by recalling some notions from \cite[Section~2]{basso-2024}. Let \(X\) be a metric space and let \(P_1(X)\) denote the set of all Radon probability measures \(\nu\) on \(X\) such that \(\int_X d(x_0,x)\, d\nu(x)<\infty\) for some \(x_0\in X\). We equip \(P_1(X)\) with the \(1\)-Wasserstein distance
\[
W_1(\nu, \nu')\coloneqq \inf_{\pi}\int_{X\times X} d(x,y)\, d\pi(x,y),
\]
where the infimum is taken over all couplings \(\pi\) of the pair \((\nu, \nu')\). Following Sturm \cite[Remark~6.4]{sturm-2003}, a \(1\)-Lipschitz map \(\beta\colon P_1(X)\to X\) is called a \textit{contracting barycenter map} if \(\beta(\delta_x)=x\) for all \(x\in X\). The following theorem is essentially due to Descombes \cite{descombes-2016}, and it relies on a barycenter construction of Es-Sahib and Heinich \cite{es-sahib-heinich-1999} and Navas \cite{navas-2013}.

\begin{Thm}[Theorem 2.7 of \cite{basso-2024}]\label{thm:bary}
Let \(X\) be a complete metric space admitting a conical bicombing \(\sigma\). Then there exists a contracting barycenter map \(\beta_\sigma\colon P_1(X)\to X\) such that \(\beta_\sigma(\nu)\in \overline{\conv}_\sigma(\spt(\nu))\) for all \(\nu\in P_1(X)\).
\end{Thm}

Here, \(\overline{\conv}_\sigma(A)\) denotes the closed \(\sigma\)-convex hull of \(A\subset X\), that is, the intersection of all closed \(\sigma\)-convex subsets of \(X\) containing \(A\). We remark that \(\beta_\sigma\) is constructed from \(\sigma\) by taking iterated midpoints and limits. Therefore, if \(f\colon X\to X\) is a continuous map that preserves \(\sigma\), then
\begin{equation}\label{eq:equivariance}
f(\beta_\sigma(\nu))=\beta_\sigma(f_\#\nu)
\end{equation}
for all \(\nu\in P_1(X)\) with compact support. Indeed, if \(\nu=\frac{1}{n}(\delta_{x_1}+\dotsm+\delta_{x_n})\) for some \(x_1, \ldots, x_n\in X\), then this follows directly from the construction, and the general case follows by approximation, because \(f\) is uniformly continuous on the support of \(\nu\).

\subsection{Barycenters of curves}
Let \(X\) be a metric space and let \(\Cu(X)\) denote the set of all bounded maps \(\xi\colon \R\to X\) that are continuous except at finitely many points. In what follows, the elements of \(\Cu(X)\) are simply called curves. For \(\xi\), \(\xi'\in \Cu(X)\) we set
\begin{equation}\label{eq:dbar}
\bar{d}(\xi, \xi')\coloneqq \frac{1}{2}\int_{-\infty}^{\infty} d(\xi(s), \xi'(s))\, e^{-\abs{s}}\, ds.
\end{equation}
This is a two-sided version of the metric \(\bar{d}_o\) used in \cite[Section~6]{basso-2024} to compare geodesic rays issuing from \(o\). Clearly, \(\bar{d}\) is a pseudometric on \(\Cu(X)\), and \(\bar{d}(\xi, \xi')=0\) if and only if \(\xi\) and \(\xi'\) agree up to finitely many points. We will often tacitly identify a point \(x\in X\) with the constant curve \(\xi\equiv x\). Notice that \(\bar{d}(x,y)=d(x,y)\) for all \(x\), \(y\in X\), because \(\frac{1}{2}\int_{-\infty}^{\infty} e^{-\abs{s}}\, ds=1\).

\begin{Def}\label{def:bary}
Let \(X\) denote a metric space. A \(1\)-Lipschitz map \(\beta\colon \Cu(X)\to X\) is called a \textit{barycenter map for curves} if \(\beta(x)=x\) for all \(x\in X\). We use \(\Ba(X)\) to denote the set of all barycenter maps for curves in \(X\).
\end{Def}

Hence, if \(\beta\in \Ba(X)\), then
\begin{equation}\label{eq:lip}
d(\beta(\xi), \beta(\xi'))\leq \bar{d}(\xi, \xi') \quad\text{ and }\quad d(\beta(\xi), x)\leq \bar{d}(\xi, x)
\end{equation}
for all \(\xi\), \(\xi'\in \Cu(X)\) and all \(x\in X\). In particular, every closed ball containing the image of \(\xi\) also contains \(\beta(\xi)\). If \(X\) is a Banach space, then \(\xi\mapsto \frac{1}{2}\int_{-\infty}^{\infty} \xi(s)\, e^{-\abs{s}}\, ds\) is an example of a barycenter map for curves. More generally, every contracting barycenter map \(\beta_0\colon P_1(X)\to X\) induces a barycenter map for curves. Indeed, let \(\mu\) denote the measure on \(\R\) with density \(\frac{1}{2}e^{-\abs{s}}\). If \(\xi\), \(\xi'\in \Cu(X)\), then \((\xi, \xi')_\#\mu\) is a coupling of \((\xi_\#\mu, \xi'_\#\mu)\), and so
\[
W_1(\xi_\#\mu, \xi'_\#\mu)\leq \bar{d}(\xi, \xi').
\]
Therefore, \(\xi\mapsto \beta_0(\xi_\#\mu)\) defines an element of \(\Ba(X)\). Integrals of maps with values in \(X\) were already introduced by Descombes in \cite[Section~2]{descombes-2016} by means of barycenters. In \cite[Lemma~3.2]{descombes-2016}, they are used to improve the Lipschitz constant of certain maps from balls in a normed space to~\(X\).

\begin{Rem}\label{rem:relation}
Every \(\beta\in \Ba(X)\) in turn induces a conical bicombing on \(X\). To see this, let \(x\), \(y\in X\) and \(t\in [0,1]\), and let \(\xi\) be the curve with \(\xi(s)=x\) if \(s<s_t\) and \(\xi(s)=y\) if \(s\geq s_t\), where \(s_t\in [-\infty, \infty]\) is chosen such that \(\mu([s_t, \infty))=t\). As in \cite[Lemma~2.5]{basso-2024}, it follows that \((x,y,t)\mapsto \beta(\xi)\) defines a conical bicombing on \(X\). Hence, in view of Theorem~\ref{thm:bary}, a complete metric space \(X\) admits a conical bicombing if and only if \(\Ba(X)\) is non-empty. This should be compared with \cite[Theorem~2.6]{basso-2024}.
\end{Rem}

\subsection{The moduli space \texorpdfstring{\(\Ba_\sigma(X)\)}{B(X)}}
In this subsection, let \(X\) be a proper metric space and let \(\sigma\) be a conical bicombing on \(X\). To prove Theorem~\ref{thm:main}, we only need barycenter maps that are compatible with \(\sigma\) in the following sense. We use \(\Ba_\sigma(X)\subset \Ba(X)\) to denote the subset of all \(\beta\in \Ba(X)\) such that for all \(\xi\in \Cu(X)\),
\begin{enumerate}[label=(B\arabic*)]
\item\label{it:B1} \(f(\beta(\xi))=\beta(f\circ \xi)\) for every continuous map \(f\colon X\to X\) that preserves \(\sigma\);
\item\label{it:B2} \(\beta(\xi)\in A\) for every closed \(\sigma\)-convex subset \(A\subset X\) with \(\xi(\R)\subset A\);
\item\label{it:B3} \(\beta(\xi)=\beta(\xi^-)\), where \(\xi^-\) denotes the curve \(s\mapsto \xi(-s)\).
\end{enumerate}
Notice that the curve \(f\circ \xi\) in \ref{it:B1} is contained in \(\Cu(X)\). Indeed, as \(X\) is proper, continuous maps \(X\to X\) map bounded sets to bounded sets.

\begin{Lem}\label{lem:nonempty}
The set \(\Ba_\sigma(X)\) is non-empty.
\end{Lem}

\begin{proof}
Let \(\beta_\sigma\) be the contracting barycenter map from Theorem~\ref{thm:bary}. As explained above, \(\beta(\xi)\coloneqq \beta_\sigma(\xi_\#\mu)\) defines an element of \(\Ba(X)\). Since \(X\) is proper, the support of \(\xi_\#\mu\) is compact, and so property \ref{it:B1} follows from \eqref{eq:equivariance}. Clearly, \ref{it:B3} holds because \(\xi^-_\#\mu=\xi_\#\mu\). If \(A\subset X\) is closed and \(\sigma\)-convex, and \(\xi(\R)\subset A\), then \(\spt(\xi_\#\mu)\subset A\) and thus \(\beta(\xi)\in \overline{\conv}_\sigma(\spt(\xi_\#\mu))\subset A\). This proves \ref{it:B2}.
\end{proof}

In the following, we equip \(\Ba(X)\) with a metric that turns \(\Ba_\sigma(X)\) into a compact metric space. Since \(X\) is separable, there exists a sequence \((\xi_k)_{k\geq 1}\) in \(\Cu(X)\) which is dense with respect to \(\bar{d}\). For example, we may consider all step functions with rational jump points and values in a countable dense subset of \(X\). Fix \(o\in X\) and let \(D_o\colon \Ba(X)\times \Ba(X)\to \R\) be defined by
\[
D_o(\beta, \beta')\coloneqq \sup\Bigl\{\, \frac{2^{-k}}{1+\bar{d}(\xi_k, o)}\, d(\beta(\xi_k), \beta'(\xi_k)) : k\geq 1 \Bigr\}.
\]
By \eqref{eq:lip}, we have \(d(\beta(\xi_k), \beta'(\xi_k))\leq 2\, \bar{d}(\xi_k, o)\) for all \(k\geq 1\), and so \(D_o\) is well-defined. As the sequence \((\xi_k)\) is dense and all maps in \(\Ba(X)\) are \(1\)-Lipschitz, it follows that \(D_o\) is a metric on \(\Ba(X)\), and that \(D_o(\beta_n, \beta)\to 0\) if and only if \(\beta_n(\xi)\to \beta(\xi)\) for all \(\xi\in \Cu(X)\). The following lemma is the analogue of \cite[Lemmas~4.1 and 4.2]{basso-2024}.

\begin{Lem}\label{lem:moduli}
The metric space \((\Ba_\sigma(X), D_o)\) is compact. Moreover, for all \(\beta\), \(\beta'\in \Ba_\sigma(X)\), the map \(\Phi_{\beta\beta'}\colon [0,1]\to \Ba_\sigma(X)\) defined by
\[
t\mapsto \Biggl\{
\begin{aligned}
\Phi_{\beta\beta'}(t)\colon \Cu(X)&\to X\\
\xi&\mapsto \sigma(\beta(\xi), \beta'(\xi), t)
\end{aligned}
\]
is a geodesic from \(\beta\) to \(\beta'\), and \((\beta, \beta', t)\mapsto \Phi_{\beta\beta'}(t)\) is a conical bicombing on \((\Ba_\sigma(X), D_o)\).
\end{Lem}

\begin{proof}
Let \((\beta_n)\) be a sequence in \(\Ba_\sigma(X)\). By \eqref{eq:lip}, for each \(k\geq 1\) the points \(\beta_n(\xi_k)\), \(n\geq 1\), are contained in the closed ball with center \(o\) and radius \(\bar{d}(\xi_k, o)\). As \(X\) is proper, this ball is compact. Thus, by a diagonal argument, we may suppose that \((\beta_n(\xi_k))_{n\geq 1}\) converges for every \(k\geq 1\). Since the maps \(\beta_n\) are \(1\)-Lipschitz, it follows that \((\beta_n(\xi))_{n\geq 1}\) is a Cauchy sequence for every \(\xi\in \Cu(X)\). We set \(\beta(\xi)\coloneqq \lim_{n\to \infty} \beta_n(\xi)\). Clearly, \(\beta\in \Ba_\sigma(X)\), and \(D_o(\beta_n, \beta)\to 0\) as \(n\to \infty\). This shows that \((\Ba_\sigma(X), D_o)\) is compact.

Now, let \(\beta\), \(\beta'\in \Ba_\sigma(X)\) and \(t\in [0,1]\). Using that \(\sigma\) is conical, we obtain
\[
d(\Phi_{\beta\beta'}(t)(\xi), \Phi_{\beta\beta'}(t)(\xi'))\leq (1-t)\, d(\beta(\xi), \beta(\xi'))+t\, d(\beta'(\xi), \beta'(\xi'))\leq \bar{d}(\xi, \xi')
\]
for all \(\xi\), \(\xi'\in \Cu(X)\). Consequently, \(\Phi_{\beta\beta'}(t)\in \Ba(X)\), and it is easy to check that \(\Phi_{\beta\beta'}(t)\) also satisfies \ref{it:B1}, \ref{it:B2} and \ref{it:B3}. As a result, \(\Phi_{\beta\beta'}\) is well-defined. The rest of the proof is analogous to the proof of \cite[Lemma~4.1]{basso-2024}. Since \(\sigma\) is a conical bicombing, we have
\[
d(\Phi_{\beta\beta'}(t)(\xi_k), \Phi_{\beta\beta'}(t')(\xi_k))=\abs{t-t'}\, d(\beta(\xi_k), \beta'(\xi_k))
\]
and
\[
d(\Phi_{\beta_1\beta_2}(t)(\xi_k), \Phi_{\beta_1'\beta_2'}(t)(\xi_k))\leq (1-t)\, d(\beta_1(\xi_k), \beta_1'(\xi_k))+t\, d(\beta_2(\xi_k), \beta_2'(\xi_k))
\]
for all \(k\geq 1\). By the definition of \(D_o\), this implies \(D_o(\Phi_{\beta\beta'}(t), \Phi_{\beta\beta'}(t'))=\abs{t-t'}\, D_o(\beta, \beta')\) and \(D_o(\Phi_{\beta_1\beta_2}(t), \Phi_{\beta_1'\beta_2'}(t))\leq (1-t)\, D_o(\beta_1, \beta_1')+t\, D_o(\beta_2, \beta_2')\), as desired.
\end{proof}

We remark that exactly the same argument shows that \((\Ba(X), D_o)\) is compact and admits a conical bicombing.

\subsection{A fixed point result}
In \cite{basso-2024}, fixed points on \(\CBI(X)\) are obtained by means of a result of Kijima \cite{kijima-1987} about semigroups of \(1\)-Lipschitz maps. The self-maps of \(\Ba_\sigma(X)\) that we consider in the next section are continuous, but we do not know whether they are \(1\)-Lipschitz with respect to a suitable metric. For this reason, we use the following version of Schauder's fixed point theorem.

\begin{Prop}\label{prop:fixed}
Let \(Y\) be a non-empty compact metric space admitting a conical bicombing. Then every continuous map \(T\colon Y\to Y\) has a fixed point.
\end{Prop}

This is essentially known. By a classical result of Himmelberg \cite[Theorem~4]{himmelberg-1965}, \(Y\) is an absolute retract, and it is well-known that every compact absolute retract has the fixed point property. For the convenience of the reader, we give a short direct proof.

\begin{proof}
By Theorem~\ref{thm:bary}, there exists a contracting barycenter map \(b\colon P_1(Y)\to Y\). Let \(\varepsilon>0\). By compactness of \(Y\), there exist points \(y_1, \ldots, y_n\in Y\) and continuous functions \(\phi_1, \ldots, \phi_n\colon Y\to [0,1]\) such that \(\phi_1+\dotsm+\phi_n=1\) and \(\phi_i(y)=0\) whenever \(d(y, y_i)\geq \varepsilon\). We put \(\Delta\coloneqq \{w\in [0,1]^n : w_1+\dotsm+w_n=1\}\) and \(\phi\coloneqq (\phi_1, \ldots, \phi_n)\colon Y\to \Delta\), and we let \(\psi\colon \Delta\to Y\) be defined by
\[
\psi(w)\coloneqq b\bigl(w_1\delta_{y_1}+\dotsm+w_n\delta_{y_n}\bigr).
\]
As \(b\) is \(1\)-Lipschitz, \(\psi\) is continuous and
\begin{equation}\label{eq:schauder}
d(\psi(\phi(y)), y)\leq W_1\Bigl(\sum_{i=1}^n \phi_i(y)\, \delta_{y_i},\, \delta_y\Bigr)=\sum_{i=1}^n \phi_i(y)\, d(y_i, y)\leq \varepsilon
\end{equation}
for all \(y\in Y\). By Brouwer's fixed point theorem, the continuous map \(\phi\circ T\circ \psi\colon \Delta\to \Delta\) has a fixed point \(w\). Letting \(y\coloneqq \psi(w)\), we find that \(y=\psi(\phi(T(y)))\), and thus \eqref{eq:schauder} yields \(d(y, T(y))\leq \varepsilon\). As \(\varepsilon>0\) was arbitrary and \(Y\) is compact, it follows that \(T\) has a fixed point.
\end{proof}

\section{Changing the scale}\label{sec:scale}

\subsection{Weighted averages}
To begin, we consider real-valued functions. We say that \(f\colon \R\to \R\) is \textit{admissible} if \(f\) is continuous except at finitely many points and there exists \(c\geq 0\) such that \(\abs{f(t)}\leq c\,(1+\abs{t})\) for all \(t\in \R\). For \(h>0\) and \(f\) admissible, let \(K_hf\colon \R\to \R\) be defined by
\begin{equation}\label{eq:kernel}
K_h f(t)\coloneqq \frac{1}{2}\int_{-\infty}^{\infty} f(t+hs)\, e^{-\abs{s}}\, ds=\frac{1}{2h}\int_{-\infty}^{\infty} f(s)\, e^{-\abs{t-s}/h}\, ds.
\end{equation}
Thus, \(K_hf(t)\) is a weighted average of \(f\) around \(t\). Clearly, \(K_h\) is linear and monotone, and \(K_hf=f\) whenever \(f\) is affine. Suppose now that \(f\) is bounded. A straightforward computation shows that \(u\coloneqq K_hf\) is a bounded \(C^1\)-function such that
\begin{equation}\label{eq:ode}
u-h^2u''=f
\end{equation}
at all points where \(f\) is continuous. In fact, \(u\) is the only bounded \(C^1\)-function with this property. Indeed, the difference \(v\) of two such functions satisfies \(v-h^2v''=0\) up to finitely many points, and since \(v\) is bounded, this is only possible if \(v=0\).

The following lemma is the reason for our choice of the weight \(e^{-\abs{s}}\). It shows how \(K_1\) can be expressed in terms of \(K_{1/\lambda}\).

\begin{Lem}\label{lem:scalar}
Let \(\lambda>1\), let \(f\) be a bounded admissible function, and set \(u\coloneqq K_1f\). Then
\begin{equation}\label{eq:resolvent}
u=K_{1/\lambda}\bigl((1-\lambda^{-2})\, u+\lambda^{-2} f\bigr).
\end{equation}
\end{Lem}

\begin{proof}
By \eqref{eq:ode}, we have \(u-u''=f\). Multiplying this equation by \(\lambda^{-2}\) and adding \((1-\lambda^{-2})\,u\) on both sides, we obtain
\[
u-\lambda^{-2}u''=(1-\lambda^{-2})\, u+\lambda^{-2}f,
\]
and so \eqref{eq:resolvent} follows from the uniqueness statement above.
\end{proof}

In fact, up to scaling, \(e^{-\abs{s}}\) is the only symmetric weight with finite second moment for which such a formula holds; see Lemma~\ref{lem:weight}.

\subsection{The maps \texorpdfstring{\(S_\lambda\)}{S}}
In this subsection, let \(X\) be a metric space and let \(\sigma\) be a conical bicombing on \(X\). For \(\beta\in \Ba(X)\), \(h>0\), and \(\xi\in \Cu(X)\), we define \(\beta_h\xi\colon \R\to X\) by
\[
\beta_h\xi(t)\coloneqq \beta(\xi(t+h\,\cdot)),
\]
where \(\xi(t+h\,\cdot)\) denotes the curve \(s\mapsto \xi(t+hs)\). Thus, \(\beta_h\xi\) consists of the barycenters of \(\xi\) at the scale \(h\). It follows directly from \eqref{eq:lip} that
\begin{equation}\label{eq:lip-h}
d(\beta_h\xi, \beta_h\xi')\leq K_h[d(\xi, \xi')]
\end{equation}
for all \(\xi\), \(\xi'\in \Cu(X)\). Here and in what follows, \(d(\xi, \xi')\) denotes the function \(t\mapsto d(\xi(t), \xi'(t))\). Notice that \(\beta_h\xi\) is bounded, and that \(\beta_h\xi\) is continuous, since \(\bar{d}(\xi(t+h\,\cdot), \xi(t'+h\,\cdot))\to 0\) as \(t'\to t\) by dominated convergence. In particular, \(\beta_h\xi\in \Cu(X)\).

Given \(\eta\), \(\xi\in \Cu(X)\) and \(p\in [0,1]\), we let \(\sigma(\eta, \xi, p)\in \Cu(X)\) denote the curve \(t\mapsto \sigma(\eta(t), \xi(t), p)\). Because of \eqref{eq:conical}, we have
\begin{equation}\label{eq:conical-curves}
d(\sigma(\eta, \xi, p), \sigma(\eta', \xi', p))\leq (1-p)\, d(\eta, \eta')+p\, d(\xi, \xi')
\end{equation}
for all \(\eta\), \(\eta'\), \(\xi\), \(\xi'\in \Cu(X)\).

For \(\lambda>1\) we now define \(S_\lambda\colon \Ba(X)\to \Ba(X)\) by
\[
\beta\mapsto \Biggl\{
\begin{aligned}
S_\lambda(\beta)\colon \Cu(X)&\to X\\
\xi&\mapsto \beta_{1/\lambda}\bigl(\sigma(\beta_1\xi, \xi, \lambda^{-2})\bigr)(0).
\end{aligned}
\]
Thus, to obtain \(S_\lambda(\beta)(\xi)\) we take the convex combination \(\sigma(\beta_1\xi, \xi, \lambda^{-2})\) of \(\beta_1\xi\) and \(\xi\), and then apply \(\beta\) at the smaller scale \(\frac{1}{\lambda}\). To see that \(S_\lambda\) is well-defined, let \(\beta\in \Ba(X)\). If \(\xi\in \Cu(X)\) is constant, then \(\beta_1\xi=\xi\), and thus \(S_\lambda(\beta)(x)=x\) for all \(x\in X\). Now, let \(\xi\), \(\xi'\in \Cu(X)\) and set \(f\coloneqq d(\xi, \xi')\). By combining \eqref{eq:lip-h} with \eqref{eq:conical-curves}, we find that
\[
d\bigl(S_\lambda(\beta)(\xi), S_\lambda(\beta)(\xi')\bigr)\leq K_{1/\lambda}\bigl((1-\lambda^{-2})\,K_1f+\lambda^{-2}f\bigr)(0)=K_1f(0)=\bar{d}(\xi, \xi'),
\]
where the first equality is due to Lemma~\ref{lem:scalar}. Hence, \(S_\lambda(\beta)\) is \(1\)-Lipschitz, and so \(S_\lambda(\beta)\in \Ba(X)\), as desired.

The following lemma shows that for fixed points of \(S_\lambda\) the change of scale is possible at every scale \(h>0\).

\begin{Lem}\label{lem:invariant}
Let \(\lambda>1\) and suppose that \(\beta\in \Ba(X)\) satisfies \(S_\lambda(\beta)=\beta\). Then
\begin{equation}\label{eq:invariant}
\beta_h\xi=\beta_{h/\lambda}\bigl(\sigma(\beta_h\xi, \xi, \lambda^{-2})\bigr)
\end{equation}
for all \(h>0\) and all \(\xi\in \Cu(X)\).
\end{Lem}

\begin{proof}
Let \(\xi\in \Cu(X)\), \(h>0\), and \(t\in \R\), and consider the curve \(\zeta\coloneqq \xi(t+h\,\cdot)\). By definition, \(\beta(\zeta)=\beta_h\xi(t)\) and \(\beta_1\zeta(s)=\beta_h\xi(t+hs)\) for all \(s\in \R\). Therefore, \(\sigma(\beta_1\zeta, \zeta, \lambda^{-2})\) is equal to the curve \(\sigma(\beta_h\xi, \xi, \lambda^{-2})(t+h\,\cdot)\), and since \(S_\lambda(\beta)=\beta\), we obtain
\[
\beta_h\xi(t)=S_\lambda(\beta)(\zeta)=\beta_{1/\lambda}\bigl(\sigma(\beta_1\zeta, \zeta, \lambda^{-2})\bigr)(0)=\beta_{h/\lambda}\bigl(\sigma(\beta_h\xi, \xi, \lambda^{-2})\bigr)(t),
\]
as was to be shown.
\end{proof}

If \(X\) is a Banach space and \(\sigma\) is given by linear segments, then \eqref{eq:invariant} is just a reformulation of the differential equation \eqref{eq:ode-intro} from the introduction. For \(\CAT(0)\) spaces, it is related to the resolvent identity; see Remark~\ref{rem:resolvent}. In the following, we show that \(S_\lambda\) has a fixed point whenever \(X\) is proper.

\begin{Lem}\label{lem:continuous}
Suppose that \(X\) is proper and let \(\lambda>1\). Then \(S_\lambda(\beta)\in \Ba_\sigma(X)\) for all \(\beta\in \Ba_\sigma(X)\), and the restriction \(S_\lambda\colon \Ba_\sigma(X)\to \Ba_\sigma(X)\) is continuous with respect to \(D_o\).
\end{Lem}

\begin{proof}
We abbreviate \(\zeta_{\beta, \xi}\coloneqq \sigma(\beta_1\xi, \xi, \lambda^{-2})\) for \(\beta\in \Ba_\sigma(X)\) and \(\xi\in \Cu(X)\). Thus, \(S_\lambda(\beta)(\xi)=\beta(\zeta_{\beta, \xi}(\tfrac{1}{\lambda}\,\cdot))\). To begin, we show that \(S_\lambda(\beta)\in \Ba_\sigma(X)\). If \(f\colon X\to X\) is a continuous map that preserves \(\sigma\), then \(f\circ \beta_1\xi=\beta_1(f\circ \xi)\) by \ref{it:B1}, and so \(f\circ \zeta_{\beta, \xi}=\zeta_{\beta, f\circ \xi}\). By applying \ref{it:B1} once again, we find that \(S_\lambda(\beta)\) satisfies \ref{it:B1}. Next, suppose that \(A\subset X\) is closed and \(\sigma\)-convex, and \(\xi(\R)\subset A\). Because of \ref{it:B2}, the curve \(\beta_1\xi\) is contained in \(A\), and hence the same is true for \(\zeta_{\beta, \xi}\). It follows that \(S_\lambda(\beta)(\xi)\in A\), and so \(S_\lambda(\beta)\) satisfies \ref{it:B2} as well. Finally, \ref{it:B3} implies that \(\beta_1(\xi^-)=(\beta_1\xi)^-\). Therefore, \(\zeta_{\beta, \xi^-}=(\zeta_{\beta, \xi})^-\), and using \ref{it:B3} once again, we obtain \(S_\lambda(\beta)(\xi^-)=S_\lambda(\beta)(\xi)\). This proves that \(S_\lambda(\beta)\in \Ba_\sigma(X)\).

We proceed to show that \(S_\lambda\) is continuous. Let \((\beta_n)\) be a sequence in \(\Ba_\sigma(X)\) that converges to \(\beta\in \Ba_\sigma(X)\). Fix \(\xi\in \Cu(X)\) and set \(\zeta_n\coloneqq \zeta_{\beta_n, \xi}\) and \(\zeta\coloneqq \zeta_{\beta, \xi}\). For every \(s\in \R\), we have \(\beta_n(\xi(s+\,\cdot))\to \beta(\xi(s+\,\cdot))\) as \(n\to \infty\), and thus \(\zeta_n(s)\to \zeta(s)\) because of \eqref{eq:conical}. Moreover, all these curves are contained in one fixed ball. Hence, by dominated convergence, \(\bar{d}(\zeta_n(\tfrac{1}{\lambda}\,\cdot), \zeta(\tfrac{1}{\lambda}\,\cdot))\to 0\). As the maps \(\beta_n\) are \(1\)-Lipschitz, it follows that
\[
d\bigl(S_\lambda(\beta_n)(\xi), S_\lambda(\beta)(\xi)\bigr)\leq \bar{d}\bigl(\zeta_n(\tfrac{1}{\lambda}\,\cdot), \zeta(\tfrac{1}{\lambda}\,\cdot)\bigr)+d\bigl(\beta_n(\zeta(\tfrac{1}{\lambda}\,\cdot)), \beta(\zeta(\tfrac{1}{\lambda}\,\cdot))\bigr),
\]
and the right-hand side converges to zero as \(n\to \infty\). Since \(\xi\in \Cu(X)\) was arbitrary, this shows that \(D_o(S_\lambda(\beta_n), S_\lambda(\beta))\to 0\), as desired.
\end{proof}

By combining the results above, we obtain the following proposition, which is the main step in the proof of Theorem~\ref{thm:main}.

\begin{Prop}\label{prop:existence}
Let \(X\) be a proper metric space and let \(\sigma\) be a conical bicombing on \(X\). Then for every \(\lambda>1\) there exists \(\beta\in \Ba_\sigma(X)\) such that \(S_\lambda(\beta)=\beta\).
\end{Prop}

\begin{proof}
By Lemmas~\ref{lem:nonempty} and \ref{lem:moduli}, \((\Ba_\sigma(X), D_o)\) is a non-empty compact metric space admitting a conical bicombing. Because of Lemma~\ref{lem:continuous}, the statement now follows from Proposition~\ref{prop:fixed}.
\end{proof}

\section{Constructing conical bicombings from barycenter maps}\label{sec:constr}

\subsection{Preparatory lemmas}
We retain the notation from Section~\ref{sec:scale}. In this subsection, we establish two elementary lemmas about the operators \(K_h\), which will be used to compare curves in \(X\) with each other. The first lemma can be seen as a maximum principle.

\begin{Lem}\label{lem:max}
Let \(I\subset \R\) be a bounded open interval, \(h>0\), and let \(f\) be an admissible function. If \(f\leq 0\) on \(\R\setminus I\) and \(f\leq K_hf\) on \(I\), then \(f\leq 0\).
\end{Lem}

\begin{proof}
Let \(\ell\) denote the length of \(I\) and suppose that \(m\coloneqq \sup\{f(t) : t\in I\}\) is positive. If \(t\in I\) and \(t+hs\in I\), then \(\abs{s}<\ell/h\). Hence,
\begin{equation}\label{eq:max}
f(t)\leq K_hf(t)\leq \frac{m}{2}\int_{-\ell/h}^{\ell/h} e^{-\abs{s}}\, ds=\bigl(1-e^{-\ell/h}\bigr)\, m
\end{equation}
for all \(t\in I\), and thus \(m\leq (1-e^{-\ell/h})\,m\). This is a contradiction.
\end{proof}

To apply Lemma~\ref{lem:max}, we need suitable comparison functions. They are provided by the following lemma.

\begin{Lem}\label{lem:affine}
Let \(a<b\) and \(h>0\). Suppose that \(g\colon \R\to \R\) is affine on each of the intervals \((-\infty, a]\), \((a,b)\) and \([b, \infty)\), and let \(l\) denote the affine function that agrees with \(g\) on \((a,b)\). If \(g(a-h)=l(a-h)\) and \(g(b+h)=l(b+h)\), then \(K_hg=g\) on \((a,b)\).
\end{Lem}

\begin{proof}
Let \(f\coloneqq g-l\). On \((-\infty, a]\), the function \(f\) is affine and vanishes at \(a-h\). Hence, on this interval it is a multiple of \(s\mapsto s-a+h\). Since
\[
\int_{-\infty}^{a} (s-a+h)\, e^{(s-a)/h}\, ds=\int_0^\infty (h-r)\, e^{-r/h}\, dr=0,
\]
it follows that \(\int_{-\infty}^a f(s)\, e^{-\abs{t-s}/h}\, ds=0\) for all \(t\in (a,b)\). By symmetry, the integral over \([b,\infty)\) vanishes as well. As \(f=0\) on \((a,b)\), we find that \(K_hf=0\) on \((a,b)\). Therefore, \(K_hg=K_hl=l=g\) on \((a,b)\), as was to be shown.
\end{proof}

\subsection{Approximate geodesics}
In the remainder of this section, let \(X\) be a complete metric space. The following lemma is the analogue of \cite[Lemma~5.2]{basso-2024}. Equation \eqref{eq:upsilon} below replaces \cite[Equation~(5.6)]{basso-2024}, and \(h\) plays the role of \(\frac{1}{n}\).

\begin{Lem}\label{lem:approx}
Let \(\beta\in \Ba(X)\) and \(h>0\). Then for all \(x\), \(y\in X\) there exists a unique curve \(\upsilon_{xy}^h\in \Cu(X)\) such that \(\upsilon_{xy}^h(t)=x\) for all \(t\leq 0\), \(\upsilon_{xy}^h(t)=y\) for all \(t\geq 1\), and
\begin{equation}\label{eq:upsilon}
\upsilon_{xy}^h(t)=\beta\bigl(\upsilon_{xy}^h(t+h\,\cdot)\bigr)
\end{equation}
for all \(t\in (0,1)\). Moreover, for all \(x\), \(y\), \(x'\), \(y'\in X\) and all \(t\), \(t'\in [0,1]\),
\begin{enumerate}
\item\label{it:ap1} \(d(\upsilon^h_{xy}(t), \upsilon^h_{x'y'}(t))\leq (1-t)\, d(x,x')+t\, d(y,y')+h\max\{d(x,x'), d(y,y')\}\);
\item\label{it:ap2} \(d(\upsilon^h_{xy}(t), \upsilon^h_{xy}(t'))\leq (\abs{t-t'}+h)\, d(x,y)\).
\end{enumerate}
\end{Lem}

\begin{proof}
Fix \(x\), \(y\in X\). Let \(\mathcal{V}\) denote the set of all bounded maps \(\upsilon\colon \R\to X\) that are continuous on \((0,1)\) and satisfy \(\upsilon(t)=x\) for \(t\leq 0\) and \(\upsilon(t)=y\) for \(t\geq 1\). Equipped with the supremum distance, \(\mathcal{V}\) is a complete metric space. Since \(\beta_h\upsilon\) is continuous for all \(\upsilon\in \Cu(X)\), every curve with the desired properties is contained in \(\mathcal{V}\). For \(\upsilon\in \mathcal{V}\) let \(F(\upsilon)\in \mathcal{V}\) be defined by \(F(\upsilon)(t)\coloneqq \beta_h\upsilon(t)\) for all \(t\in (0,1)\). Let \(\upsilon\), \(\upsilon'\in \mathcal{V}\). Since \(d(\upsilon, \upsilon')\) vanishes on \(\R\setminus (0,1)\), it follows as in \eqref{eq:max} that
\[
d(F(\upsilon)(t), F(\upsilon')(t))\leq K_h[d(\upsilon, \upsilon')](t)\leq \bigl(1-e^{-1/h}\bigr)\, \sup_{s\in (0,1)} d(\upsilon(s), \upsilon'(s))
\]
for all \(t\in (0,1)\). Now, Banach's fixed point theorem tells us that there exists a unique \(\upsilon\in \mathcal{V}\) such that \(F(\upsilon)=\upsilon\). This proves the first part.

Next, we show \eqref{it:ap1}. We set \(c\coloneqq d(x,x')\) and \(c'\coloneqq d(y,y')\). Let \(g\colon \R\to \R\) be equal to \(c\) on \((-\infty, 0]\), equal to \(c'\) on \([1,\infty)\), and
\[
g(t)\coloneqq c+\frac{t+h}{1+2h}\,(c'-c)
\]
for all \(t\in (0,1)\). By Lemma~\ref{lem:affine}, we have \(K_hg=g\) on \((0,1)\). Now, consider the function \(f\coloneqq d(\upsilon^h_{xy}, \upsilon^h_{x'y'})-g\). Clearly, \(f=0\) on \(\R\setminus (0,1)\), and because of \eqref{eq:lip-h} and \eqref{eq:upsilon}, \(f\leq K_hf\) on \((0,1)\). Thus, Lemma~\ref{lem:max} tells us that \(f\leq 0\). Since \(g(t)\leq (1-t)\,c+t\,c'+h\,\abs{c-c'}\) for all \(t\in (0,1)\), this implies \eqref{it:ap1}.

It remains to show \eqref{it:ap2}. Notice that \(\upsilon^h_{xx}\equiv x\) and \(\upsilon^h_{yy}\equiv y\). Therefore, by \eqref{it:ap1},
\begin{equation}\label{eq:endpoints}
d(x, \upsilon^h_{xy}(t))\leq (t+h)\, d(x,y) \quad\text{ and }\quad d(\upsilon^h_{xy}(t), y)\leq (1-t+h)\, d(x,y)
\end{equation}
for all \(t\in [0,1]\). Let \(0\leq t<t'\leq 1\) and set \(\kappa\coloneqq t'-t\). We may suppose that \(\kappa<1\). We abbreviate \(\upsilon\coloneqq \upsilon^h_{xy}\) and consider the function
\[
f(r)\coloneqq d(\upsilon(r), \upsilon(r+\kappa))-(\kappa+h)\, d(x,y).
\]
If \(r\leq 0\), then \(\upsilon(r)=x\) and thus \(f(r)\leq 0\) by \eqref{eq:endpoints}. Similarly, if \(r\geq 1-\kappa\), then \(\upsilon(r+\kappa)=y\) and we also have \(f(r)\leq 0\). Finally, if \(r\in (0,1-\kappa)\), then \eqref{eq:upsilon} holds at \(r\) and at \(r+\kappa\), and so \(f(r)\leq K_hf(r)\) by \eqref{eq:lip-h}. Hence, \(f\leq 0\) by Lemma~\ref{lem:max}, and \eqref{it:ap2} follows by setting \(r=t\).
\end{proof}

For example, if \(X\) is a Banach space and \(\beta(\xi)=\frac{1}{2}\int_{-\infty}^{\infty} \xi(s)\, e^{-\abs{s}}\, ds\), then it follows from Lemma~\ref{lem:affine} that
\[
\upsilon^h_{xy}(t)=x+\frac{t+h}{1+2h}\,(y-x)
\]
for all \(t\in (0,1)\). Thus, if \(x\neq y\), then \(\upsilon^h_{xy}\) is not continuous at \(0\) and \(1\), but \(\upsilon^h_{xy}(t)\) converges to \((1-t)x+ty\) as \(h\to 0\). For a general \(\beta\in \Ba(X)\) it is not clear whether \(\upsilon^h_{xy}\) converges as \(h\to 0\). However, if \(\beta\) is a fixed point of \(S_\lambda\), then the curves \(\upsilon^h_{xy}\) and \(\upsilon^{\lambda h}_{xy}\) are close to each other.

\begin{Lem}\label{lem:compare}
Let \(\sigma\) be a conical bicombing on \(X\) and suppose that \(\beta\in \Ba(X)\) satisfies \(S_\lambda(\beta)=\beta\) for some \(\lambda>1\). Then
\[
d(\upsilon^{h}_{xy}(t), \upsilon^{\lambda h}_{xy}(t))\leq \lambda h\, d(x,y)
\]
for all \(x\), \(y\in X\), all \(h>0\), and all \(t\in [0,1]\).
\end{Lem}

\begin{proof}
We abbreviate \(\upsilon\coloneqq \upsilon^h_{xy}\), \(\upsilon'\coloneqq \upsilon^{\lambda h}_{xy}\), and \(c\coloneqq \lambda h\, d(x,y)\). Let \(\eta\coloneqq \beta_{\lambda h}\upsilon'\) and \(\zeta\coloneqq \sigma(\eta, \upsilon', \lambda^{-2})\). Then \(\eta=\beta_h\zeta\) by Lemma~\ref{lem:invariant}. By definition of \(\upsilon'\), we have \(\eta=\upsilon'\) on \((0,1)\), and hence also \(\zeta=\upsilon'\) on \((0,1)\). It follows that \(\upsilon=\beta_h\upsilon\) and \(\upsilon'=\beta_h\zeta\) on \((0,1)\), and thus \eqref{eq:lip-h} yields
\begin{equation}\label{eq:compare}
d(\upsilon, \upsilon')\leq K_h[d(\upsilon, \zeta)] \quad\text{ on } (0,1).
\end{equation}
We claim that
\begin{equation}\label{eq:outside}
d(\upsilon(t), \zeta(t))\leq c
\end{equation}
for all \(t\in \R\setminus (0,1)\). Let \(t\leq 0\). Then \(\upsilon(t)=\upsilon'(t)=x\), and since \(\zeta(t)\) lies on a geodesic from \(\eta(t)\) to \(x\), it suffices to show that \(d(x, \eta(t))\leq c\). By \eqref{eq:endpoints}, \(d(x, \upsilon'(s))\leq (s+\lambda h)\, d(x,y)\) for all \(s>0\). As \(\upsilon'(s)=x\) for all \(s\leq 0\), it follows from \eqref{eq:lip-h} that
\[
d(x, \eta(t))\leq \frac{d(x,y)}{2\lambda h}\int_0^{\infty} (s+\lambda h)\, e^{(t-s)/(\lambda h)}\, ds=e^{t/(\lambda h)}\, \lambda h\, d(x,y)\leq c.
\]
The case \(t\geq 1\) is analogous, and \eqref{eq:outside} follows.

Now, let \(f\colon \R\to \R\) be defined by \(f\coloneqq d(\upsilon, \upsilon')-c\) on \((0,1)\) and \(f\coloneqq 0\) on \(\R\setminus (0,1)\). Since \(\zeta=\upsilon'\) on \((0,1)\), it follows from \eqref{eq:outside} that \(d(\upsilon, \zeta)\leq f+c\) on \(\R\). Therefore, \eqref{eq:compare} implies that \(f\leq K_hf\) on \((0,1)\), and it follows from Lemma~\ref{lem:max} that \(f\leq 0\). This completes the proof.
\end{proof}

\subsection{The bicombings \texorpdfstring{\(\gamma^{(\lambda)}\)}{gamma}}
We are now in a position to construct the conical bicombings \(\gamma^{(\lambda)}\) from Section~\ref{sec:strategy}. Equation \eqref{eq:ruler} below should be compared with \cite[Equation~(5.7)]{basso-2024}.

\begin{Prop}\label{prop:gamma}
Let \(\sigma\) be a conical bicombing on \(X\) and suppose that \(\beta\in \Ba(X)\) satisfies \(S_\lambda(\beta)=\beta\) for some \(\lambda>1\). Then \(\gamma\colon X\times X\times [0,1]\to X\) defined by
\[
\gamma(x,y,t)\coloneqq \lim_{k\to \infty} \upsilon_{xy}^{h_k}(t), \quad\text{ where } h_k\coloneqq \lambda^{-k},
\]
is a conical bicombing on \(X\), and
\begin{equation}\label{eq:ruler}
\gamma_{xy}((1-r)a+rb)=\gamma\bigl(\gamma_{xy}(a), \gamma_{xy}(b), r\bigr)
\end{equation}
for all \(x\), \(y\in X\), all \(r\in [0,1]\), and all \(0\leq a<b\leq 1\) such that \(b-a=\lambda^{-j}\) for some integer \(j\geq 0\).
\end{Prop}

\begin{proof}
We set \(C\coloneqq \sum_{i\geq 0}\lambda^{-i}=\frac{\lambda}{\lambda-1}\). By Lemma~\ref{lem:compare}, \(d(\upsilon^{h_{i+1}}_{xy}(t), \upsilon^{h_i}_{xy}(t))\leq h_i\, d(x,y)\) for all \(i\geq 0\). Hence, the limit exists and
\begin{equation}\label{eq:rate}
d(\upsilon^{h_k}_{xy}(t), \gamma_{xy}(t))\leq \sum_{i\geq k} h_i\, d(x,y)=C h_k\, d(x,y)
\end{equation}
for all \(k\geq 0\) and all \(t\in [0,1]\). By letting \(k\to \infty\) in Lemma~\ref{lem:approx}\eqref{it:ap2}, we find that \(d(\gamma_{xy}(t), \gamma_{xy}(t'))\leq \abs{t-t'}\, d(x,y)\) for all \(t\), \(t'\in [0,1]\). Since \(\gamma_{xy}(0)=x\) and \(\gamma_{xy}(1)=y\), these inequalities must be equalities, and so \(\gamma\) is a bicombing. Moreover, it follows from Lemma~\ref{lem:approx}\eqref{it:ap1} that \(\gamma\) is conical.

We proceed to show \eqref{eq:ruler}. Let \(I\coloneqq (a,b)\) with \(b-a=\lambda^{-j}\), and put \(z\coloneqq \gamma_{xy}(a)\) and \(w\coloneqq \gamma_{xy}(b)\). For \(k\geq j\) we abbreviate \(h\coloneqq h_k\) and compare the curves
\[
\upsilon\coloneqq \upsilon^{h}_{xy} \quad\text{ and }\quad \omega(t)\coloneqq \upsilon^{h_{k-j}}_{zw}\bigl(\tfrac{t-a}{b-a}\bigr).
\]
Since \(h_{k-j}=\frac{h}{b-a}\), it follows from \eqref{eq:upsilon} that \(\omega=\beta_h\omega\) on \(I\). Clearly, we also have \(\upsilon=\beta_h\upsilon\) on \(I\), and hence \(d(\upsilon, \omega)\leq K_h[d(\upsilon, \omega)]\) on \(I\) by \eqref{eq:lip-h}. Next, we estimate \(d(\upsilon, \omega)\) on \(\R\setminus I\). Let \(t\leq a\). By construction, \(\omega(t)=z\). If \(t\geq 0\), then \eqref{eq:rate} yields
\[
d(\upsilon(t), \omega(t))\leq d(\upsilon(t), \gamma_{xy}(t))+d(\gamma_{xy}(t), \gamma_{xy}(a))\leq \bigl(Ch+(a-t)\bigr)\, d(x,y),
\]
and if \(t<0\), then \(d(\upsilon(t), \omega(t))=d(x,z)=a\, d(x,y)\leq (a-t)\, d(x,y)\). The same argument applies to \(t\geq b\). Therefore, \(d(\upsilon, \omega)\leq g\cdot d(x,y)\) on \(\R\setminus I\), where
\[
g(t)\coloneqq Ch+\dist(t, I) \,\text{ for } t\in \R\setminus I \quad\text{ and }\quad g(t)\coloneqq (C+1)\,h \,\text{ for } t\in I.
\]
Notice that \(g(a-h)=g(b+h)=(C+1)\,h\), and thus \(K_hg=g\) on \(I\) by Lemma~\ref{lem:affine}. By applying Lemma~\ref{lem:max} to \(f\coloneqq d(\upsilon, \omega)-g\cdot d(x,y)\), we obtain
\[
d(\upsilon(t), \omega(t))\leq (C+1)\, h\, d(x,y)
\]
for all \(t\in I\). By letting \(k\to \infty\), it follows that \(\gamma_{xy}(t)=\gamma_{zw}\bigl(\tfrac{t-a}{b-a}\bigr)\) for all \(t\in I\). This proves \eqref{eq:ruler}.
\end{proof}

If \(\beta\) is contained in \(\Ba_\sigma(X)\), then \(\gamma\) inherits the following properties.

\begin{Lem}\label{lem:inherit}
Let \(\gamma\) be as in Proposition~\ref{prop:gamma} and suppose that \(X\) is proper and \(\beta\in \Ba_\sigma(X)\). Then \(\gamma\) is reversible, every continuous map \(X\to X\) that preserves \(\sigma\) also preserves \(\gamma\), and every closed \(\sigma\)-convex subset of \(X\) is \(\gamma\)-convex.
\end{Lem}

\begin{proof}
Let \(x\), \(y\in X\) and \(h>0\). Because of \ref{it:B3}, the curve \(t\mapsto \upsilon^h_{xy}(1-t)\) has the defining properties of \(\upsilon^h_{yx}\). Hence, \(\upsilon^h_{xy}(1-t)=\upsilon^h_{yx}(t)\) for all \(t\in \R\), and it follows that \(\gamma\) is reversible. Similarly, if \(f\colon X\to X\) is a continuous map that preserves \(\sigma\), then by \ref{it:B1} the curve \(f\circ \upsilon^h_{xy}\) has the defining properties of \(\upsilon^h_{f(x)f(y)}\), and thus \(f\) preserves \(\gamma\). Finally, let \(A\subset X\) be closed and \(\sigma\)-convex, and suppose that \(x\), \(y\in A\). By \ref{it:B2}, the contraction \(F\) from the proof of Lemma~\ref{lem:approx} maps curves in \(A\) to curves in \(A\). Hence, \(\upsilon^h_{xy}\) is contained in \(A\) for every \(h>0\), and since \(A\) is closed, \(\gamma_{xy}(\cdot)\) is contained in \(A\) as well.
\end{proof}

\section{Proofs of the main results}\label{sec:proof}

\subsection{Proof of Theorem~\ref{thm:main}}
Now, we have everything at hand to prove Theorem~\ref{thm:main}. The last step of the proof takes place in the moduli space \(\CBI(X)\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each \(n\geq 1\) let \(\lambda_n\coloneqq 1+\frac{1}{n}\). By Proposition~\ref{prop:existence}, there exists \(\beta^{(n)}\in \Ba_\sigma(X)\) such that \(S_{\lambda_n}(\beta^{(n)})=\beta^{(n)}\). Let \(\gamma^{(n)}\in \CBI(X)\) denote the corresponding conical bicombing from Proposition~\ref{prop:gamma}. By \cite[Lemma~4.2]{basso-2024}, the moduli space \(\CBI(X)\) is compact with respect to the topology of uniform convergence on compact sets. Hence, by passing to a subsequence, we may suppose that \((\gamma^{(n)})\) converges to some \(\gamma\in \CBI(X)\).

In the following, we show that \(\gamma\) has the desired properties. To begin, we prove that \(\gamma\) is consistent. Let \(x\), \(y\in X\), \(r\in [0,1]\), and \(0\leq a<b\leq 1\). Since \(\lambda_n\to 1\) as \(n\to \infty\), there exist integers \(j_n\geq 0\) such that \(\lambda_n^{-j_n}\leq b-a\) and \(b_n\coloneqq a+\lambda_n^{-j_n}\to b\) as \(n\to \infty\). By \eqref{eq:ruler},
\[
\gamma^{(n)}_{xy}((1-r)a+rb_n)=\gamma^{(n)}\bigl(\gamma^{(n)}_{xy}(a), \gamma^{(n)}_{xy}(b_n), r\bigr)
\]
for all \(n\geq 1\). By letting \(n\to \infty\) and using that \(\gamma^{(n)}\to \gamma\) uniformly on compact sets, we obtain
\[
\gamma_{xy}((1-r)a+rb)=\gamma\bigl(\gamma_{xy}(a), \gamma_{xy}(b), r\bigr).
\]
In particular, letting \(a=0\), we get \(\gamma(x,y,rb)=\gamma(x, \gamma_{xy}(b), r)\). By Lemma~\ref{lem:inherit}, each \(\gamma^{(n)}\) is reversible, and so \(\gamma\) is reversible as well. This proves that \(\gamma\) is consistent. Finally, due to Lemma~\ref{lem:inherit}, each \(\gamma^{(n)}\) satisfies \eqref{it:main1} and \eqref{it:main2}. Clearly, these properties are preserved under pointwise limits. This completes the proof.
\end{proof}

\subsection{Proofs of the corollaries}
Corollary~\ref{cor:equivariant} is an immediate consequence of Theorem~\ref{thm:main} and the results from \cite{basso-2024, lang-2013} quoted in the introduction. We conclude the article with the proof of Corollary~\ref{cor:flat-torus} and some remarks.

\begin{proof}[Proof of Corollary~\ref{cor:flat-torus}]
Let \(\sigma\) be a \(\Gamma\)-equivariant conical bicombing on \(X\), and let \(\gamma\) be the consistent conical bicombing from Theorem~\ref{thm:main}. Since every element of \(\Gamma\) acts by an isometry that preserves \(\sigma\), it follows that \(\gamma\) is \(\Gamma\)-equivariant as well. Now, the desired result is a direct consequence of \cite[Theorem~1.2]{descombes-lang-2016}.
\end{proof}

\begin{Rem}
The assumption that \(X\) is proper is mainly used to guarantee that the moduli spaces \(\Ba_\sigma(X)\) and \(\CBI(X)\) are compact. The results of Section~\ref{sec:constr} are valid for all complete metric spaces. In particular, if \(X\) is complete and \(S_\lambda\) has a fixed point in \(\Ba(X)\) for some \(\lambda>1\), then \(X\) admits a conical bicombing satisfying \eqref{eq:ruler}. We do not know whether such fixed points exist if \(X\) is not proper, and Question~\ref{qe:descombes-lang} remains open in this case.
\end{Rem}

The next lemma shows that, up to scaling, \(e^{-\abs{s}}\) is the only symmetric weight with finite second moment for which a formula as in Lemma~\ref{lem:scalar} holds.

\begin{Lem}\label{lem:weight}
Let \(w\colon \R\to [0,\infty)\) be an even integrable function such that \(\int_{-\infty}^{\infty} w(s)\, ds=1\) and \(\int_{-\infty}^{\infty} s^2\, w(s)\, ds<\infty\). For \(h>0\) and \(f\colon \R\to \R\) bounded and continuous, let
\[
A_hf(t)\coloneqq \int_{-\infty}^{\infty} f(t+hs)\, w(s)\, ds.
\]
Suppose that there exist \(\lambda>1\) and \(p>0\) such that
\begin{equation}\label{eq:weight}
A_1f=A_{1/\lambda}\bigl((1-p)\, A_1f+p f\bigr)
\end{equation}
for all such functions \(f\). Then \(p=\lambda^{-2}\), and there exists \(a>0\) such that \(w(s)=\frac{1}{2a}\, e^{-\abs{s}/a}\) for almost all \(s\in \R\).
\end{Lem}

\begin{proof}
For \(\omega\in \R\) we set \(\hat{w}(\omega)\coloneqq \int_{-\infty}^{\infty} \cos(\omega s)\, w(s)\, ds\). Since \(w\) is even, the function \(f(t)\coloneqq \cos(\omega t)\) satisfies \(A_hf=\hat{w}(h\omega)\, f\) for all \(h>0\), and so \eqref{eq:weight} yields
\begin{equation}\label{eq:what}
\hat{w}(\omega)=\hat{w}\bigl(\tfrac{\omega}{\lambda}\bigr)\bigl((1-p)\, \hat{w}(\omega)+p\bigr)
\end{equation}
for all \(\omega\in \R\). If \(\hat{w}(\omega)=0\), then \(\hat{w}(\tfrac{\omega}{\lambda})=0\) by \eqref{eq:what}, and by iterating this we get \(\hat{w}(\lambda^{-j}\omega)=0\) for all \(j\geq 1\). This is impossible, because \(\hat{w}\) is continuous and \(\hat{w}(0)=1\). Hence, \(\hat{w}\) has no zeros. We set \(g\coloneqq \frac{1}{\hat{w}}-1\) and divide \eqref{eq:what} by \(\hat{w}(\omega)\, \hat{w}(\tfrac{\omega}{\lambda})\). This gives \(g(\tfrac{\omega}{\lambda})=p\, g(\omega)\), and therefore
\[
\bigl(\tfrac{\omega}{\lambda}\bigr)^{-2} g\bigl(\tfrac{\omega}{\lambda}\bigr)=\lambda^2 p\; \omega^{-2} g(\omega)
\]
for all \(\omega\neq 0\). Since \(w\) has finite second moment, \(\omega^{-2}g(\omega)\) converges to \(c\coloneqq \frac{1}{2}\int_{-\infty}^{\infty} s^2\, w(s)\, ds>0\) as \(\omega\to 0\). It follows that \(\lambda^2p=1\), and by iterating the equation above we find that \(\omega^{-2}g(\omega)=(\lambda^{-j}\omega)^{-2}g(\lambda^{-j}\omega)\) for all \(j\geq 1\). By letting \(j\to \infty\), we obtain \(g(\omega)=c\, \omega^2\), and so \(\hat{w}(\omega)=(1+c\, \omega^2)^{-1}\) for all \(\omega\in \R\). The function \(s\mapsto \frac{1}{2a}\, e^{-\abs{s}/a}\) with \(a\coloneqq \sqrt{c}\) has the same Fourier transform. As integrable functions with the same Fourier transform agree almost everywhere, this completes the proof.
\end{proof}

\begin{Rem}\label{rem:resolvent}
Equation~\eqref{eq:invariant} can be seen as a version of the resolvent identity. To explain this, let \(X\) be a complete \(\CAT(0)\) space and let \(\sigma\) denote the unique bicombing on \(X\). In this case, Theorem~\ref{thm:main} is trivial, but it turns out that the maps \(S_\lambda\) have an explicit common fixed point. Let \(I\subset \R\) be a bounded interval. For \(h>0\) and \(\xi\in \Cu(X)\) we let \(J_h\xi\colon I\to X\) denote the unique minimizer of the functional
\[
\eta\mapsto \int_I h^2\abs{\dot{\eta}(t)}^2+d(\eta(t), \xi(t))^2\, dt,
\]
where \(\eta\colon I\to X\) ranges over all absolutely continuous curves, and \(\abs{\dot{\eta}}\) denotes the metric derivative of \(\eta\). In other words, \(J_h\) is the resolvent of the Dirichlet energy on \(L^2(I, X)\). By a result of Mayer \cite[Lemma~1.10]{mayer-1998}, we have
\[
J_h\xi=J_{h/\lambda}\bigl(\sigma(J_h\xi, \xi, \lambda^{-2})\bigr)
\]
for all \(\lambda>1\), which is of the same form as \eqref{eq:invariant}. Moreover, if \(\xi'\in \Cu(X)\) is another curve, then \(u\coloneqq d(J_h\xi, J_h\xi')\) satisfies \(u-h^2u''\leq d(\xi, \xi')\) in the weak sense. This follows from the minimality of \(J_h\xi\) and \(J_h\xi'\) by moving the points \(J_h\xi(t)\) and \(J_h\xi'(t)\) towards each other along the geodesic between them. Using this inequality, it is not difficult to see that the curves \(J_h\xi\) converge locally uniformly to a curve \(\beta_h\xi\) as \(I\) exhausts \(\R\), and that \(\beta(\xi)\coloneqq \beta_1\xi(0)\) defines an element of \(\Ba(X)\) with \(S_\lambda(\beta)=\beta\) for all \(\lambda>1\).

For a general metric space with a conical bicombing, the functional above can have many minimizers. However, if \(X\) is proper and \(\sigma\) is consistent, then the maps \(S_\lambda\) still have a common fixed point in \(\Ba_\sigma(X)\). By Theorem~\ref{thm:main}, every proper metric space with a conical bicombing admits such a \(\sigma\). To find a common fixed point, we first show that if \(\beta\in \Ba_\sigma(X)\) is fixed by \(S_\lambda\) and by \(S_\mu\), then it is also fixed by \(S_{\lambda\mu}\). Let \(\xi\in \Cu(X)\) and set \(\eta\coloneqq \beta_1\xi\) and \(\zeta\coloneqq \sigma(\eta, \xi, \lambda^{-2})\). Then \(\eta=\beta_{1/\lambda}\zeta\) by Lemma~\ref{lem:invariant}. By applying this lemma once again, now to \(\mu\) and the curve \(\zeta\), we obtain
\[
\eta=\beta_{1/(\lambda\mu)}\bigl(\sigma(\eta, \zeta, \mu^{-2})\bigr)=\beta_{1/(\lambda\mu)}\bigl(\sigma(\eta, \xi, (\lambda\mu)^{-2})\bigr),
\]
where the second equality holds because \(\sigma\) is consistent. Hence, \(S_{\lambda\mu}(\beta)=\beta\). In particular, every fixed point of \(S_\lambda\) is also fixed by \(S_{\lambda^j}\) for all \(j\geq 1\). Now, for each \(n\geq 1\) let \(\lambda_n\coloneqq 1+\frac{1}{n}\) and let \(\beta^{(n)}\in \Ba_\sigma(X)\) be a fixed point of \(S_{\lambda_n}\). By Lemma~\ref{lem:moduli}, we may suppose that \((\beta^{(n)})\) converges to some \(\beta\in \Ba_\sigma(X)\). Let \(\mu>1\). As \(\lambda_n\to 1\), there exist integers \(j_n\geq 1\) such that \(\mu_n\coloneqq \lambda_n^{j_n}\to \mu\) as \(n\to \infty\). For each \(\xi\in \Cu(X)\), the curves \(\beta^{(n)}_1\xi\) are equicontinuous by \eqref{eq:lip}. Therefore, it follows as in the proof of Lemma~\ref{lem:continuous} that \(S_{\mu_n}(\beta^{(n)})\to S_\mu(\beta)\), and since \(S_{\mu_n}(\beta^{(n)})=\beta^{(n)}\), we find that \(S_\mu(\beta)=\beta\).
\end{Rem}

\end{document}